\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Hasse defects for separable additive polynomials}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={First Failures and Sharp Hasse Defects for Separable Additive Polynomials},
  pdfkeywords={additive polynomials, Hasse principle, global function fields, local cohomology, Galois modules}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\HH}{H^1_{\mathrm{cyc}}}
\newcommand{\cD}{\mathcal D}

\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\UT}{UT}
\DeclareMathOperator{\Tr}{Tr}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{First Failures and Sharp Hasse Defects for\\ Separable Additive Polynomials}

\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
For a separable additive polynomial $P$ over a global function field $K$ of characteristic $p$, consider the classes $[a]\in K/P(K)$ for which $P(X)=a$ is everywhere locally soluble. Over each fixed $K$ the least degree admitting a nonzero such class is $p^3$ for odd $p$ and $16$ for $p=2$. The respective maximum dimensions at that degree are one and two over $\F_p$. We give explicit equations attaining every dimension and classify the actions on the roots that attain the maximum. At degree sixteen in characteristic two, the passage from almost all places to all places preserves every class or eliminates every nonzero class. We characterize the two outcomes using fixed planes of involutions and give two polynomials with the same splitting field for which the outcomes differ.
\end{abstract}

\noindent\textbf{Keywords.} Additive polynomials, Hasse principle, global function fields, Galois modules, local cohomology, Artin--Schreier extensions.

\section{The first degree of failure}

Over a global function field $K$, suppose that $P(X)=a$ has a solution in $K_v$ for every place $v$. How small can the degree of $P$ be if the equation has no solution in $K$? For an additive polynomial there is a second question. With $P$ fixed, how many independent failures can occur as $a$ varies?

We consider separable additive polynomials in characteristic $p$. They have the form
\[
           P(X)=\sum_{i=0}^n c_i X^{p^i},\qquad c_i\in K,\qquad c_0c_n\ne0.
\]
The image $P(K)$ is a vector space over $\F_p$. Two right-hand sides differing by an element of $P(K)$ give equations related by a translation over $K$. Define the \emph{Hasse defect} and its dimension by
\begin{equation}\label{eq:def}
 \cD_K(P)=\ker\left(K/P(K)\longrightarrow\prod_v K_v/P(K_v)\right),
 \qquad \delta_K(P)=\dim_{\F_p}\cD_K(P).
\end{equation}
The product runs over all places, even those ramified in the splitting field.

\begin{theorem}[First degree and all defect dimensions]\label{thm:main}
For each fixed global function field $K$, the table gives the least degree for which $\cD_K(P)$ can be nonzero and all values of $\delta_K(P)$ at that degree.
\begin{center}\normalfont
\begin{tabular}{@{}lccc@{}}
\toprule
Characteristic & Least degree & Dimensions & Maximum of $|\cD_K(P)|-1$\\
\midrule
$p$ odd & $p^3$ & $0,1$ & $p-1$\\
$2$ & $16$ & $0,1,2$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

For instance, one polynomial over $\F_2(t)$ of degree sixteen has three nonzero locally soluble classes. Section~\ref{sec:examples} lists their representatives. We can recognize the maximum from the action on the roots.

Let $M=\ker P$ in a separable closure, $L=K(M)$ and $G=\Gal(L/K)$, acting faithfully on $M$. For each $v$, choose a place of $L$ over $v$ and write $D_v\le G$ for the decomposition group. Its order does not depend on this choice. Write
\[
 U=\left\{u_s=\mat{1&s\\0&1}:s\in\F_4\right\},
 \qquad B=\left\{\mat{a&b\\0&a^{-1}}:a\in\F_4^\times,\ b\in\F_4\right\}.
\]

\begin{theorem}[Equality in characteristic two]\label{thm:binary}
Suppose $p=2$ and $\deg P=16$. Then $\delta_K(P)=2$ if and only if both of the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Under some $\F_2$-linear identification $M\simeq\F_4^2$, the image of $G$ is one of $U$, $B$, $\SL_2(\F_4)$ in its natural action.
\item For every place $v$, the order of $D_v$ is not divisible by $4$.
\end{enumerate}
For each of the three actions in \textup{(i)}, failure of \textup{(ii)} gives $\delta_K(P)=0$.
\end{theorem}

The $\F_4$-structure here is on the root space. The ground field need not contain $\F_4$. Condition (ii) is automatic at unramified places because the Sylow $2$-subgroups in (i) are elementary abelian of order four. Corollary~\ref{cor:odd} gives the odd-characteristic criterion.

How do ramified places affect the other actions? Let $\cD_K^\omega(P)$ consist of the classes $[a]\in K/P(K)$ for which $P(X)=a$ is soluble at all but finitely many places. The next test applies to \emph{every} root action in degree sixteen.

\begin{theorem}[From almost all places to all places]\label{thm:places}
Suppose $p=2$ and $\deg P=16$. If some $D_v$ contains distinct involutions $g,h$ such that
\[
                          M^g=M^h,\qquad \dim_{\F_2} M^g=2,
\]
then $\cD_K(P)=0$. Otherwise $\cD_K(P)=\cD_K^\omega(P)$.
\end{theorem}

Here $M^g=\ker(g-1)$. Only ramified places need to be checked, since a cyclic group has at most one involution. The conclusions coincide when $\cD_K^\omega(P)=0$. For two polynomials with the same splitting field, Proposition~\ref{prop:pair} gives $\dim\cD_K^\omega(P)=1$ for both but different everywhere local defects.

\subsection{Relation to earlier work}

The kernel of restriction to cyclic subgroups is a standard tool in local--global divisibility. Dvornicich and Zannier~\cite[Remark~3.6]{DZ} identified the exceptional three-dimensional Sylow action for odd $p$ and noted vanishing in dimension three for $p=2$. Their four-dimensional example, with the basis reordered as $e_1,e_3,e_2,e_4$, gives the action and nonzero cocycle used for $P_0$ in Section~\ref{sec:examples}.

There is an exact connection with divisibility on Drinfeld modules~\cite{Heiden}. For $n\ge1$ choose a separating parameter $\tau$ of $K/\F_p$. With $T\mapsto \tau$, the assignment $\phi_T=(\tau/c_0)P$ defines a rank-$n$ Drinfeld module over $\F_p[T]$ with coefficients in $K$. Multiplying right-hand sides by $\tau/c_0$ identifies~\eqref{eq:def} with its divisibility kernel for $T$. The everywhere local descent in Proposition~\ref{prop:descent} is therefore contained in van der Heiden~\cite[Propositions~3.2.3--3.2.4]{Thesis}. We give a direct proof.

All three actions in Theorem~\ref{thm:binary} have precedents. For $U$ and $B$ the cyclic kernel of dimension two over $\F_2$ follows from the rank-two calculations for coefficient field $\F_4$ in~\cite[Propositions~3.2.10--3.2.11 and Lemma~3.2.12]{Thesis}. Proposition~3.2.13 there isolates the extra local restrictions at places with $p^2\mid |D_v|$ in the triangular case. Jannsen~\cite[p.~157]{Jannsen} records the natural $\SL_2(\F_4)$ example.

For faithful irreducible modules, Guralnick and Hoffman~\cite[Theorem~1]{GH} bound the full $H^1$ by half the module dimension and constrain equality. This already gives the upper bound in the irreducible binary case. We treat arbitrary four-dimensional binary modules, including reducible ones. Theorem~\ref{thm:detect} shows that a nonzero cyclic kernel forces a pair as in Theorem~\ref{thm:places}, and restriction to the subgroup generated by \emph{any} such pair is injective. The proof uses the range-compatible maps of~\cite{Pazzis} on spaces of two-by-two matrices.

For the arithmetic constructions, Creutz and Voloch~\cite[proof of Proposition~19]{CV} used the same two Artin--Schreier equations over $\F_2(t)$ in an elliptic divisibility problem. Once a suitable Galois extension is given, abstract realization of a root module also follows by the normal basis method used in~\cite[Lemma~32]{Kuhlmann}. Indeed, for a normal basis generator $b$ of $L/K$ and any $\F_p$-linear injection $\psi:M\to K$, the map $m\mapsto\sum_{g\in G}\psi(g^{-1}m)g(b)$ is an equivariant embedding. Taking the product over the embedded space gives a root polynomial. Section~\ref{sec:examples} supplies coefficients and representatives directly, with $K$ fixed in advance.

Sections~\ref{sec:descent}--\ref{sec:small} treat descent and odd characteristic. Sections~\ref{sec:binary}--\ref{sec:images} treat the binary case. The examples complete the proof of Theorem~\ref{thm:main}.

\section{The root field and the local conditions}\label{sec:descent}

For a finite group $H$ acting on an $\F_p$-space $M$, a cocycle is a map $c:H\to M$ with $c(gh)=c(g)+g c(h)$. We use the convention $\partial m(g)=(g-1)m$ for coboundaries. The quotient of cocycles by coboundaries is $H^1(H,M)$. Put
\[
 \HH(H,M)=\ker\left(H^1(H,M)\longrightarrow
                 \prod_{C\le H\ \mathrm{cyclic}} H^1(C,M)\right).
\]
A class belongs to this kernel exactly when
\begin{equation}\label{eq:local}
                          c(g)\in(g-1)M\quad\text{for every }g\in H.
\end{equation}
Indeed, agreement with a coboundary at a generator gives agreement on the whole cyclic subgroup. We call these classes cyclically trivial.

\begin{proposition}[Descent to a single field]\label{prop:descent}
With $M,L,G$ as in Section~1, there are natural identifications
\begin{equation}\label{eq:descent}
 \cD_K(P)\simeq\ker\left(H^1(G,M)\longrightarrow\prod_v H^1(D_v,M)\right)
                 \ \subseteq\ \HH(G,M)\simeq\cD_K^\omega(P).
\end{equation}
In particular the defect is finite. If every $D_v$ is cyclic, the inclusion is equality.
\end{proposition}

\begin{proof}
The roots of $P$ form an $\F_p$-space of dimension $n$, since $P$ is separable of degree $p^n$. For $[a]\in\cD_K^\omega(P)$, choose $x$ with $P(x)=a$. All roots are $x+M$, so $E=L(x)$ is Galois over $K$. Every element of $\Gal(E/K)$ fixes some point of $x+M$. Indeed each conjugacy class occurs as a Frobenius class at infinitely many unramified places by the global-field Chebotarev theorem~\cite[Theorem~3.2]{Conrad}, so we may take a place where $P(X)=a$ has a local root. The decomposition group there fixes that root. Fixing some root is invariant under conjugacy. The Dirichlet density version used here allows constant field extensions.

The subgroup $\Gal(E/L)$ acts by translations on $x+M$. A translation fixing one point is trivial. Thus $x\in L$, and the same $L$ works for all $[a]\in\cD_K^\omega(P)$. The cocycle $g\mapsto gx-x$ has values in $M$. Changing $x$ changes it by a coboundary, and adding $P(y)$ with $y\in K$ to $a$ leaves its class unchanged. The map is linear, and a coboundary gives $x-m\in K$ for some $m\in M$, proving injectivity.

Conversely, let $c:G\to M$ be a cocycle. Choose $b\in L$ with $\Tr_{L/K}(b)=1$, possible by separability. Then
\[
                 x=-\sum_{g\in G} c(g)\,g b
          \quad\text{satisfies}\quad hx-x=c(h).
\]
This follows by replacing $h c(g)$ by $c(hg)-c(h)$ in the sum. Consequently $P(x)\in K$. At a place over $v$, the coset $x+M$ contains a $D_v$-fixed point exactly when $c|_{D_v}$ is a coboundary. In the completion this fixed point belongs to $K_v$, and any root in $K_v$ is among the roots $x+M$. This proves the first isomorphism. By Chebotarev every cyclic subgroup of $G$ occurs up to conjugacy infinitely often as an unramified decomposition group. Conversely, all unramified decomposition groups are cyclic and only finitely many places ramify. This gives the second isomorphism and identifies the inclusion.
\end{proof}

\subsection{Reduction to a Sylow subgroup}

Restriction to any subgroup of index prime to $p$ is injective on $H^1(H,M)$. Indeed a cocycle gives the affine action $g*x=gx+c(g)$. A subgroup-fixed point gives an orbit whose size divides the index. Its average is defined in $M$ and is fixed by $H$, so the cocycle is a coboundary. In particular we may bound $\HH(H,M)$ by restriction to a Sylow $p$-subgroup. We may also pass to the faithful image of the action. A cocycle satisfying~\eqref{eq:local} vanishes on the kernel and descends, and inflation preserves~\eqref{eq:local} and reflects coboundaries.

Suppose a Sylow $p$-subgroup $S$ of $H$ is elementary abelian of order $p^2$. For $H=G$ in~\eqref{eq:descent}, we have
\begin{equation}\label{eq:dichotomy}
 \cD_K(P)\simeq
 \begin{cases}
    \HH(G,M) & \text{if }p^2\nmid |D_v|\text{ for all }v,\\
    0        & \text{if }p^2\mid |D_v|\text{ for some }v.
 \end{cases}
\end{equation}
In the first case every $D_v$ has cyclic Sylow $p$-subgroup, so cyclic triviality forces vanishing on $D_v$ by injectivity. In the second case one $D_v$ contains a Sylow $p$-subgroup of $G$, so restriction to this $D_v$ is itself injective.

\begin{lemma}[Normalizer test]\label{lem:transfer}
If $S$ is an elementary abelian Sylow $p$-subgroup of $H$ of order $p^2$, restriction gives
\[
             \HH(H,M)\ \simeq\ \HH(S,M)^{N_H(S)} .
\]
Here $h$ in the normalizer acts by $c(s)\mapsto h c(h^{-1}sh)$.
\end{lemma}

\begin{proof}
Restrictions are invariant in cohomology since conjugation changes a cocycle by a coboundary. For surjectivity we spell out the degree-one transfer argument, a special case of the stable elements method~\cite{Brown}. Take a representative $c$ of an invariant class on $S$. For each left coset $x\in H/S$ choose a representative $r_x$. Define
\[
       b(g)=\sum_{x\in H/S}r_{gx}\,c(r_{gx}^{-1}g r_x).
\]
Substituting a product and reindexing gives $b(gh)=b(g)+g b(h)$. Replacing $r_x$ by $r_x s_x$, with $s_x\in S$, changes $b$ by the coboundary of $\sum_x r_x c(s_x)$.

To restrict to $S$, split the sum over $S$-orbits of cosets. A singleton contributes the class of $c$ by invariance. In any other orbit the stabilizer $T$ of a base coset $rS$ is a proper subgroup of $S$, hence cyclic. Choose representatives $r_x=t_x r$ with $t_x\in S$ on that orbit. For $g\in S$, the arguments of $c$ lie in $r^{-1}Tr$. There $c$ is a coboundary, say of $m$. Summation on the orbit gives the coboundary of $\sum_x r_x m$. The restriction of $[b]$ is therefore $[N_H(S):S][c]$. Divide by this nonzero scalar in $\F_p$. The resulting class is cyclically trivial on $H$ since the Sylow $p$-subgroup of any cyclic subgroup is conjugate into $S$, and restriction to that Sylow subgroup is injective.
\end{proof}

\section{The small dimensions and the odd case}\label{sec:small}

A finite $p$-group acting on a nonzero $\F_p$-space fixes a nonzero vector, by counting orbits. Induction on the quotient by a fixed line makes the action upper unitriangular. In dimensions one and two the faithful image is then cyclic. By the reductions in Section~\ref{sec:descent}, the cyclic kernel vanishes in these dimensions for every finite group.

\begin{proposition}[Dimension three]\label{prop:three}
Let $M$ have dimension three over $\F_p$. For every finite group $H$, the cyclic kernel vanishes if $p=2$ and has dimension at most one otherwise. For a faithful $p$-group and odd $p$, the bound is attained exactly by the following group up to conjugacy, with $E_{ij}$ the matrix units.
\begin{equation}\label{eq:S}
       S=\{1+xJ+yJ^2:x,y\in\F_p\},\qquad J=E_{12}+E_{23}.
\end{equation}
\end{proposition}

\begin{proof}
Reduce to a subgroup of $\UT_3(\F_p)$ and write its elements as
\[
       g(a,b,c)=\mat{1&a&b\\0&1&c\\0&0&1}.
\]
The map $g\mapsto(a,c)$ has central kernel of order $p$ on the full group. If the image is the entire plane, a commutator of lifts of two independent vectors generates the center. We then have the full group. Its generators $1+E_{12}$ and $1+E_{23}$ must have cocycle values in $\F_p e_1$ and $\F_p e_2$ by~\eqref{eq:local}. Any such pair of values is realized by a single coboundary, using the second and third coordinates of a vector.

Apart from cyclic groups, the only remaining possibility is the full inverse image of a line. For $c=0$ all cyclically trivial cocycles are homomorphisms to $\F_p e_1$ and every such homomorphism is an evaluation $(g-1)m$. For $a=0$ the group is parametrized by $(b,c)$. A cyclically trivial cocycle is a linear map into $\langle e_1,e_2\rangle$ taking each $(b,c)$ into its own span. Such a map is scalar, as is seen on a basis and its sum, and is again a coboundary.

On any other line we have $c=\lambda a$ with $\lambda\ne0$. A diagonal change of basis gives~\eqref{eq:S}. For $p=2$ the element $1+J$ has order four, so this group is cyclic. For odd $p$ put
\[
                      z=y-\tfrac12 x^2.
\]
The product law in $(x,y)$ has cross term $xx'$ in the second coordinate, so $(x,z)$ are additive coordinates on $S$. In the original coordinates $c=\lambda a$ the corresponding additive function is $b-\lambda a^2/2$. For clarity, the expression $(\lambda a^2-b)e_1$ printed in~\cite[p.~328]{DZ} needs this factor $1/2$ on its quadratic term. Without it, $b-\lambda a^2$ acquires a term $-\lambda aa^{\prime}$ in the additivity test.

Modulo the fixed line $\F_p e_1$ every cyclically trivial class is zero by the two-dimensional result. Subtracting a lifted coboundary leaves a homomorphism to $\F_p e_1$. Both $xe_1$ and $ze_1$ satisfy~\eqref{eq:local} since every nonidentity $g\in S$ has $e_1\in(g-1)M$. The coboundaries valued in this line are exactly the multiples of $xe_1$. Thus $ze_1$ represents a basis of the cyclic kernel.
\end{proof}

\begin{corollary}[Odd-characteristic criterion]\label{cor:odd}
Let $p$ be odd and $\deg P=p^3$. The defect has dimension one precisely under the following three conditions, and is zero otherwise.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In some basis a Sylow $p$-subgroup of $G$ is $S$ in~\eqref{eq:S}.
\item In that basis every element of $N_G(S)$ has bottom right entry $1$.
\item No $D_v$ has order divisible by $p^2$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:three} and Sylow restriction, nonvanishing requires (i). Assume (i). Every normalizer element $n$ preserves $M^S=\langle e_1\rangle$ and $\sum_{g\in S}(g-1)M=\langle e_1,e_2\rangle$, so it is upper triangular. With diagonal $(a,b,c)$ it satisfies
\[
                nJn^{-1}=rJ+sJ^2,\qquad r=a/b=b/c .
\]
Conjugation sends $(x,z)$ to $(rx,r^2 z+sx)$. Hence the normalizer action on the class of $ze_1$ is by $a/r^2=c$, since the remaining term is a multiple of $xe_1$. Apply Lemma~\ref{lem:transfer} and~\eqref{eq:dichotomy}.
\end{proof}

\section{Restriction to Klein four subgroups in dimension four}\label{sec:binary}

Let $M$ be a four-dimensional $\F_2$-space. Two distinct involutions $g,h\in\GL(M)$ with the same fixed plane $W$ satisfy
\begin{equation}\label{eq:plane}
          g\ne h,\qquad \im(g-1)=M^g=W=M^h=\im(h-1),\qquad \dim W=2 .
\end{equation}
Indeed $(g-1)^2=0$, and likewise for $h$. Thus $(g-1)(h-1)=(h-1)(g-1)=0$, so $R=\langle g,h\rangle$ is a Klein four group. The condition concerns the full fixed spaces. Merely fixing a common plane pointwise is weaker.

\begin{theorem}[Restriction in dimension four]\label{thm:detect}
For every $H\le\GL(M)$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\HH(H,M)\ne0$, then $H$ contains a pair as in~\eqref{eq:plane}.
\item For \emph{every} such pair in $H$, restriction
$\HH(H,M)\longrightarrow\HH(\langle g,h\rangle,M)$ is injective.
\end{enumerate}
\end{theorem}

We first study the subgroup fixing a plane pointwise and acting trivially on its quotient. Two successive restrictions then reduce a general $2$-group to this case.

\subsection{Actions by shears}\label{sec:shear}

Fix a plane $W$, set $V=M/W$ and choose a splitting $M=W\oplus V$. For a binary subspace $\mathcal A\le\Hom(V,W)$ let
\[
       N=\{n_X:X\in\mathcal A\},\qquad
       n_X=\mat{1&X\\0&1}.
\]
By~\eqref{eq:local}, a cyclically trivial cocycle takes its values in $W$, on which $N$ acts trivially. Consequently
\begin{equation}\label{eq:range}
 \HH(N,M)\simeq
 \frac{\{f:\mathcal A\to W\text{ linear}: f(X)\in\im X\text{ for all }X\}}
      {\{X\mapsto Xv:v\in V\}} .
\end{equation}
The numerator consists of the range-compatible maps studied in~\cite{Pazzis}. A pair as in~\eqref{eq:plane} with fixed plane $W$ corresponds to two distinct invertible members of $\mathcal A$.

\begin{lemma}\label{lem:shear}
Theorem~\ref{thm:detect} holds for $N$. Its cyclic kernel has dimension at most two, with equality precisely when $N$ is conjugate to $U$.
\end{lemma}

\begin{proof}
\emph{Finding two invertible maps.}
Suppose $\mathcal A$ contains no invertible map. Its nonzero members have rank one. They have a common image line or a common kernel line. Indeed two with different images must have the same kernel, as otherwise their sum is invertible. Any third rank-one member differs in image from at least one of these two, and so has that same kernel.

In the common-image case write $X=w\ell$ for fixed $w\ne0$ and varying $\ell\in V^*$. Then $f(X)$ is a linear functional of $\ell$ times $w$, hence equals $Xv$ for some $v$. In the common-kernel case write $X=w\ell$ for fixed $\ell$ and varying $w$. A linear map taking each $w$ into its span is scalar, as one sees on a basis and its sum. This also gives an evaluation. The zero space is immediate.

Now identify $V$ and $W$ by an invertible member of $\mathcal A$, denoted by $I$. Subtract a unique evaluation so that $f(I)=0$. Then
\[
                  f(Y)=f(I+Y)\in\im Y\cap\im(I+Y).
\]
If both summands of $I=Y+(I+Y)$ are singular their images are complementary lines. A nonzero normalized map therefore requires another invertible member.

\emph{Restriction to any such pair.}
Take any two distinct invertible members, using the first as $I$ and denoting the second by $C$. If a class vanishes on their span, normalize it so $f(I)=f(C)=0$. For each nonzero row $\ell\in W^*$ with $\ell C\ne\ell$, the rows $\ell,\ell C$ form a basis. Given $Y\in\mathcal A$, choose $X\in\langle I,C\rangle$ with $\ell(Y+X)=0$. Then $\ell f(Y)=\ell f(Y+X)=0$ by~\eqref{eq:range}. At most one nonzero row is fixed by $C$, so two independent rows annihilate $f(Y)$. This proves injectivity. Every pair satisfying~\eqref{eq:plane} in $N$ has fixed plane $W$, since $N$ fixes $W$ pointwise.

\emph{The bound.}
On $\langle I,C\rangle$ the normalized map is specified by an arbitrary $f(C)\in\im(I+C)$. Thus the dimension is one if $I+C$ is singular and two otherwise. In the latter case $C$ has characteristic polynomial $X^2+X+1$, so the span consists of the multiplications by $\F_4$ on itself.

If $\mathcal A$ strictly contains this field of multiplications, take a member outside it and subtract a multiplication agreeing with it at a nonzero vector. The difference $Y$ has rank one. Choose a nonzero multiplication $A$ taking $\ker Y$ onto $\im Y$. Then $(A^{-1}Y)^2=0$, so $A$ and $A+Y$ are invertible with singular sum. Injectivity for this pair bounds the dimension by one. This proves the equality assertion.
\end{proof}

For $U$ the representatives can be written explicitly. Every binary linear map $\F_4\to\F_4$ has the form $s\mapsto as+bs^2$, since the two functions $s$ and $s^2$ are independent over $\F_4$ and span a space of binary dimension four. Evaluations have $b=0$. Hence
\begin{equation}\label{eq:classes}
               \HH(U,M)=\{[u_s\mapsto(bs^2,0)]:b\in\F_4\}.
\end{equation}

\subsection{Reduction along an invariant plane}

Let $S\le\GL(M)$ be a $2$-group and $F=M^S$. If $\dim F\ge3$, the cyclic kernel is zero. Indeed, when $S$ fixes a hyperplane pointwise it acts by shears from a one-dimensional quotient. Each cocycle satisfying~\eqref{eq:local} is a linear map on the space of columns taking each column into its span. Such a map is scalar and gives a coboundary.

\begin{lemma}\label{lem:flag}
Suppose $W$ is an $S$-invariant plane with $F\subseteq W$. Let $T$ be its pointwise stabilizer in $S$ and let $N$ be the kernel of the action of $T$ on $M/W$. Then restriction $\HH(S,M)\to\HH(N,M)$ is injective.
\end{lemma}

\begin{proof}
Both $[S:T]$ and $[T:N]$ are at most two, since a $2$-subgroup of $\GL_2(\F_2)$ has order at most two. For an index-two inclusion $J\le H$, a cocycle vanishing on $J$ has a constant value $y$ on $H\setminus J$. This value is fixed by $J$ by the cocycle rule, and by any $s$ outside $J$ since $0=c(s^2)=y+sy$.

For the first restriction suppose $S\ne T$. Represent a class in the kernel by a cocycle $c$ with $c|_T=0$, subtracting a coboundary if necessary. The value $y$ outside $T$ belongs to $F$, which is the unique fixed line in $W$. If $y\ne0$, choose $u\in W\setminus F$. For every $s\notin T$ the vector $(s-1)u$ is the unique nonzero vector of $F$. Hence $c=\partial u$.

For the second restriction suppose $T\ne N$. We may assume $M^T=W$, since a larger fixed space gives vanishing. Normalize a cyclically trivial cocycle on $T$ to vanish on $N$ and suppose its value $y\in W$ outside $N$ is nonzero. All $s\in T\setminus N$ induce the same involution on $M/W$. Choose $u$ lifting its unique nonzero fixed vector. By cyclic triviality $y=(s-1)m_s$ for some $m_s$. Its image $m_s+W$ is fixed and nonzero, since $s$ fixes $W$ pointwise. Thus $y=(s-1)u$ for every such $s$. These elements generate $T$, proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:detect}]
It suffices to work with a Sylow $2$-subgroup $S$ of $H$, chosen to contain the given pair for (ii). Indeed restriction to $S$ is injective. For (i), nonvanishing implies $1\le\dim F\le2$. Choose an invariant plane $W$ containing $F$, using a fixed line in $M/F$ if $\dim F=1$. Lemmas~\ref{lem:flag} and~\ref{lem:shear} give the required pair in $N$.

For (ii), let $W$ now denote the common fixed plane of the given pair and put $R=\langle g,h\rangle$. We have $F\subseteq W$. If $S$ preserves $W$, then $R\le N$ in Lemma~\ref{lem:flag}. The same two lemmas give injectivity.

Suppose $S$ moves $W$. Choose an $S$-invariant complete flag
$I_0\subset W'\subset J_0\subset M$ of dimensions $1,2,3,4$. Since $R$ fixes $I_0$ pointwise and acts trivially on $M/J_0$, condition~\eqref{eq:plane} gives $I_0\subset W\subset J_0$. The planes $W,W'$ are distinct. In an adapted basis we have
\[
 W'=\langle e_1,e_2\rangle,\qquad W=\langle e_1,e_3\rangle,\qquad
 R=\langle 1+E_{14},\ 1+E_{12}+E_{34}\rangle .
\]
Indeed the two invertible maps $M/W\to W$ for the pair are upper triangular in the bases $(\bar e_2,\bar e_4)$ and $(e_1,e_3)$, and there are just two such invertible matrices over $\F_2$.

Choose $s\in S$ moving $W$, so $s_{23}=1$. For $x=1+E_{12}+E_{34}$, multiplication of upper unitriangular matrices gives
\[
             sxs^{-1}x^{-1}=1+E_{13}+E_{24}+\lambda E_{14},
                  \qquad \lambda\in\F_2 .
\]
Thus $R'=\langle 1+E_{14},1+E_{13}+E_{24}\rangle$ lies in $S$ and preserves $W$. The element $1+E_{13}+E_{24}$ and its product with $1+E_{14}$ have common fixed plane $W'$. A class vanishing on $R$ vanishes on the stabilizer of $W$ in $S$ by the invariant-plane case. It therefore vanishes on $R'$, and the same case applied to $W'$ gives vanishing on $S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:places}]
By Proposition~\ref{prop:descent}, the defect consists of the cyclically trivial classes that vanish on each $D_v$. If $D_v$ contains a pair satisfying~\eqref{eq:plane}, restriction to the pair's subgroup is injective by Theorem~\ref{thm:detect}(ii). If no $D_v$ contains such a pair, then every $\HH(D_v,M)$ vanishes by Theorem~\ref{thm:detect}(i), so every cyclically trivial class survives.
\end{proof}

\section{Which faithful images attain equality?}\label{sec:images}

\begin{theorem}\label{thm:images}
For every finite group $H$ and four-dimensional binary module $M$,
\[
                       \dim_{\F_2}\HH(H,M)\le 2 .
\]
Equality holds exactly when the image of $H$ on $M$ is conjugate over $\F_2$ to $U$, $B$ or $\SL_2(\F_4)$ acting on $\F_4^2$. Moreover, if a Sylow $2$-subgroup of the image is conjugate to $U$, the dimension is either zero or two.
\end{theorem}

\begin{proof}
Pass to the faithful image. Let $S$ be a Sylow $2$-subgroup of $H$. Suppose the cyclic kernel is nonzero. Choose an $S$-invariant plane $W$ containing $M^S$ as in the proof of Theorem~\ref{thm:detect}. Let $N$ be the subgroup of $S$ acting trivially on both $W$ and $M/W$. We have injections
\[
          \HH(H,M)\ \hookrightarrow\ \HH(S,M)\
                   \hookrightarrow\ \HH(N,M)
\]
by Sylow restriction and Lemma~\ref{lem:flag}. Lemma~\ref{lem:shear} proves the bound. In case of equality we may take $N=U$ and $W=\F_4\oplus0$. All classes on $U$ in~\eqref{eq:classes} then come from $H$. In particular $N_H(U)$ acts trivially on them. We must still prove that $S=U$.

\emph{The normalizer.}
A normalizer element preserves $W=M^U$. Write $A,D$ for its binary linear actions on $W,M/W$, respectively. The set of multiplication maps $m_s:x\mapsto sx$ must satisfy
\[
                A m_s D^{-1}=m_{\phi(s)}
\]
for a permutation $\phi$ of $\F_4$. Taking $s=1$ shows that $A$ is a scalar multiple of $D$. Conjugation by $D$ therefore preserves the field of multiplication maps. It induces a field automorphism $\sigma$, and evaluation at $1$ gives $D(x)=b\,\sigma(x)$, $A(x)=a\,\sigma(x)$ for nonzero $a,b$.

Conjugation sends $u_s$ to $u_{(a/b)\sigma(s)}$. Hence the induced action on the coefficient $v$ of the class $s\mapsto(vs^2,0)$ is
\[
                            v\longmapsto (b^2/a)\,\sigma(v).
\]
Triviality forces $\sigma=1$ and $a=b^2$. Thus the image on the diagonal blocks has order dividing three. Since $N$ is normal in $S$, we have $S\le N_H(U)$, and its image on these blocks is trivial. By definition of $N$ this proves $S=N=U$. The kernel on the two diagonal blocks in $N_H(U)$ consists of shears, so it is a $2$-group containing the Sylow subgroup $U$. It equals $U$, and $|N_H(U)|$ is $4$ or $12$.

If $U$ is normal in $H$, this gives $H=U$ or $|H|=12$. In the latter case choose a subgroup of order three. Averaging a projection onto $W$ gives an invariant complement for this subgroup. Changing to that complement preserves $U$ and makes the order-three subgroup diagonal with entries $b^2,b$. These matrices generate $B$ together with $U$.

\emph{Several Sylow subgroups.}
For each Sylow $2$-subgroup $S$, its fixed plane $W_S$ is the kernel and the image of $s-1$ for every $1\ne s\in S$. If two Sylow subgroups share a nonidentity element, their fixed planes agree. The intersection of $H$ with the group of all shears from the quotient to this plane is a $2$-group containing both Sylow subgroups, so they coincide. Distinct Sylow subgroups thus have trivial intersection.

Their fixed planes are disjoint off zero. Indeed, if two meet in a line $I$ and have sum $J$, the group they generate preserves the flag $I\subset J\subset M$. The kernel of its action on $J/I$ is a $2$-group, since it acts trivially on all three successive quotients. This kernel meets a Sylow subgroup nontrivially because $|\GL_2(\F_2)|=6$ and the Sylow subgroup has order four. Being normal, the kernel lies in both Sylow subgroups, a contradiction.

There are at most $15/3=5$ such planes. By conjugation $U$ acts freely on the other Sylow subgroups, since each is the unique Sylow $2$-subgroup of its normalizer. Thus in the nonnormal case there are five. Choose another fixed plane as a complement to $W$, retaining the quotient coordinate. Its orbit under $U$ consists of the four graphs $z=sx$ in coordinates $(z,x)$. Along with $W$ these are exactly the five $\F_4$-lines.

Any invertible binary linear map permuting the five lines is semilinear over $\F_4$. To see this, compose with an invertible matrix over $\F_4$ to fix the two axes and the diagonal, using the transitivity of projective linear transformations on ordered triples of distinct points. The resulting map has blocks $(A,A)$, where any invertible binary linear map on $\F_4$ is a scalar times a field automorphism, as the six such maps exhaust $\GL_2(\F_2)$. The homomorphism $H\to\Gal(\F_4/\F_2)$ is trivial, since its kernel contains $U$ and $[H:U]$ is odd. Hence $H\le\GL_2(\F_4)$.

The Sylow subgroup fixing the complementary line pointwise now consists of all lower unitriangular matrices. Indeed its elements also act trivially on the quotient and there are four of them. Along with $U$ these elementary matrices generate $\SL_2(\F_4)$. Since $|H|=5|N_H(U)|\le60=|\SL_2(\F_4)|$, equality follows.

\emph{Attainment.}
For each of the three groups the normalizer of $U$ is contained in $B$. Its action on~\eqref{eq:classes} is trivial because $b^2=a$ for the diagonal entries $a,b=a^{-1}$. Lemma~\ref{lem:transfer} gives equality. One can also see the classes directly on the largest group. For $v\in\F_4$ the formula
\begin{equation}\label{eq:globalcocycle}
    c_v\left(\mat{a&b\\c&d}\right)
                =v\mat{(ab)^2\\(cd)^2}
\end{equation}
defines a cocycle. Indeed, if the second matrix has rows $(e,f)$ and $(k,l)$, then
\[
       ((ae+bk)(af+bl))^2=a(ef)^2+(ab)^2+b(kl)^2
\]
by $el+fk=1$ and $x^4=x$. Applying the same identity to the other row proves the cocycle rule. On $U$ this gives all classes in~\eqref{eq:classes}. They are cyclically trivial by Sylow restriction on cyclic subgroups.

Finally, whenever $U$ is Sylow, Lemma~\ref{lem:transfer} identifies the cyclic kernel with the fixed space of $N_H(U)/U$ in~\eqref{eq:classes}. This quotient has odd order, so its image in $\GL_2(\F_2)$ has order one or three. An element of order three permutes the three nonzero vectors cyclically. Thus the fixed space has dimension two or zero.
\end{proof}

For example, $\GL_2(\F_4)$ contains $U$ but has zero cyclic kernel, since a nonidentity scalar fixes no nonzero class in~\eqref{eq:classes}. Thus the converse of Theorem~\ref{thm:detect}(i) fails.

\begin{proof}[Proof of Theorem~\ref{thm:binary}]
If $\delta_K(P)=2$, Proposition~\ref{prop:descent} and Theorem~\ref{thm:images} force the listed images. Each has Sylow subgroup $U$, so~\eqref{eq:dichotomy} gives the remaining necessity and sufficiency, as well as the zero assertion.
\end{proof}

\section{Explicit equations over a prescribed field}\label{sec:examples}

Fix $K$. By weak approximation~\cite[Theorem~1.3.1]{Stichtenoth}, choose $t\in K$ with a simple zero and a simple pole, allowing other zeros and poles. At two distinct places approximate a uniformizer and the inverse of a uniformizer closely enough to preserve their valuations. In $\F_p(t)$ the usual coordinate works.

\begin{lemma}[The common extension]\label{lem:AS}
Let
\begin{equation}\label{eq:AS}
       \alpha^p-\alpha=t,\qquad \beta^p-\beta=t^{-1},
       \qquad E=K(\alpha,\beta).
\end{equation}
The group $\Gal(E/K)$ consists of all translations
\[
           (r,s):(\alpha,\beta)\longmapsto(\alpha+r,\beta+s),
                              \qquad (r,s)\in\F_p^2 .
\]
Every decomposition group in $E/K$ is cyclic.
\end{lemma}

\begin{proof}
The group embeds in the translation plane. A proper image would be annihilated by a nonzero linear form, so some $a\alpha+b\beta$ with $(a,b)\ne(0,0)$ in $\F_p^2$ would belong to $K$. This would express $at+b/t$ as $y^p-y$ for $y\in K$. The left side has a pole of order one at the chosen pole or zero, whereas every pole order on the right is divisible by $p$.

At any zero of $t$ the first equation splits completely over $K_v$, by lifting the $p$ distinct roots of $X^p-X$ in the residue field. At any pole the second equation splits in the same way. In both cases the decomposition group lies in a coordinate line. At all remaining places both polynomials have integral coefficients and separable reductions, so their roots are unramified. The residue fields are finite, giving cyclic decomposition groups there as well.
\end{proof}

For a fibre in $E$, each translation may fix a different root to give local solubility everywhere. A global root must be fixed by all translations.

\subsection{Odd characteristic}

For odd $p$ define
\begin{align}
 Q(X)&=(X^p-X)^p-t^{p-1}(X^p-X),\nonumber\\
 D&=t^{-p}-t^{p-2},\qquad C=D-t^{2p}-t^{p+1},\nonumber\\
 P(X)&=Q(X)^p-C^{p-1}Q(X),\qquad a=D^p-C^{p-1}D .
 \label{eq:oddexample}
\end{align}
We claim that $[a]\ne0$ and $\cD_K(P)=\langle [a]\rangle_{\F_p}$.

Indeed $Q$ has kernel $\langle 1,\alpha\rangle_{\F_p}$. Using~\eqref{eq:AS} we have
\[
        Q(\beta)=D,\qquad Q(\alpha^2)=t^{2p}+t^{p+1}.
\]
For the second identity the first application of $X^p-X$ gives $2t\alpha+t^2$. Hence $Q(\beta-\alpha^2)=C\ne0$. Nonvanishing follows also from the pole of $D$ at a zero of $t$. The polynomial $P$ is separable additive of degree $p^3$ with
\[
             \ker P=\langle1,\alpha,\beta-\alpha^2\rangle_{\F_p},
             \qquad P(\beta)=a .
\]
The three vectors are independent by the translation of $\beta$ alone and the nonrationality of $\alpha$. The splitting field of $P$ is $E$, since $\alpha$ and $\beta-\alpha^2$ generate $E$. All roots of $P(X)=a$ lie there as well.

If $r\ne0$, the root $\beta-(s/r)\alpha$ is fixed by $(r,s)$. If $r=0$, the root $\alpha^2$ is fixed. But a root fixed by $(0,1)$ has the form $\alpha^2+b\alpha+c$ with $b,c\in\F_p$. Its difference under $(1,0)$ is $2\alpha+1+b\ne0$. Thus $[a]$ is nonzero and locally soluble everywhere. Proposition~\ref{prop:three} and~\eqref{eq:descent} give the asserted span.

\subsection{Two polynomials of degree sixteen}

For $p=2$ use the same parameter and extension. Set $W=\langle 1,t\rangle_{\F_2}$ and
\[
       Q(X)=(X^2+X)^2+t(t+1)(X^2+X),\qquad b=t^{-2}+t+1 .
\]
The two examples differ by a parameter $\epsilon\in\F_2$. Define
\begin{align}
 A_\epsilon &=t^3+\epsilon t,\qquad
 B_\epsilon=t^6+t^4+t^3+b+\epsilon t,\nonumber\\
 S_\epsilon(Y)&=Y(Y+A_\epsilon)(Y+B_\epsilon)(Y+A_\epsilon+B_\epsilon),
       \nonumber\\
 P_\epsilon(X)&=S_\epsilon(Q(X)).
 \label{eq:binaryexample}
\end{align}
The table lists right-hand sides representing every class in~\eqref{eq:def}, once each.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
Polynomial & Dimension & Representatives\\
\midrule
$P_0$ & $1$ & $0,\ S_0(b)$\\
$P_1$ & $2$ & $0,\ S_1(b),\ S_1(t),\ S_1(b+t)$\\
\bottomrule
\end{tabular}
\end{center}

To verify the table, note that $\ker Q=W$ and that $A_\epsilon,B_\epsilon$ are independent over $\F_2$ by their distinct pole orders at a pole of $t$. The polynomial $S_\epsilon$ is additive. For $A=A_\epsilon$, $B'=B_\epsilon$, its expansion is
\[
              Y^4+(A^2+AB'+B'^2)Y^2+AB'(A+B')Y.
\]
The linear coefficients of $Q$ and $S_\epsilon$ are nonzero. The identities
\begin{align*}
 Q(\alpha)&=t^3, &Q(t\alpha)&=t^6+t^4+t^3,\\
 Q(\beta)&=b, &Q(t\beta)&=t
\end{align*}
follow by substitution. More explicitly, if $y^2+y=d$ and $c\in W$, then
$Q(cy)=c^4d^2+c\,t(t+1)d$. Put
\[
 m_1=\alpha+\epsilon t\beta,\qquad m_2=t\alpha+(1+\epsilon t)\beta .
\]
Their $Q$-values are $A_\epsilon,B_\epsilon$. Thus $1,t,m_1,m_2$ form a basis of $\ker P_\epsilon$.

On this basis the translation $(r,s)$ fixes $W$ and adds to the last two vectors the columns of the following matrix, expressed in the basis $1,t$ of $W$.
\begin{equation}\label{eq:matrix}
        R_\epsilon(r,s)=
        r I+s\mat{0&1\\ \epsilon&\epsilon}.
\end{equation}
This action is faithful, so $E$ is already the splitting field of $P_\epsilon$. Every cyclically trivial cocycle has values in $W$ by~\eqref{eq:local}, hence is a binary linear map on the translation plane. Conversely such a map is cyclically trivial exactly when its value at $(r,s)$ belongs to $\im R_\epsilon(r,s)$ for all $r,s$. Subtracting a unique coboundary makes the value at $(1,0)$ zero, since $R_\epsilon(1,0)=I$. A normalized map therefore has the form $(r,s)\mapsto sw$ with $w\in W$.

For $\epsilon=1$ every nonzero pair gives determinant $r^2+rs+s^2=1$, so any $w$ works. For $\epsilon=0$ the only nonzero pair with singular matrix is $(0,1)$, and its image is $\langle1\rangle_{\F_2}$. Exactly $w=0,1$ work. The normalized maps are represented by $w\beta$, with right-hand sides $P_\epsilon(w\beta)$. Since every decomposition group is cyclic, Proposition~\ref{prop:descent} gives precisely the entries in the table. In particular the three nonzero classes for $P_1$ occur for the same polynomial.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The dimension of the root space is $\log_p\deg P$. Proposition~\ref{prop:descent}, the cyclic vanishing in dimensions at most two and Proposition~\ref{prop:three} rule out all smaller degrees. The same proposition for odd $p$ and Theorem~\ref{thm:images} for $p=2$ give the required upper bounds. Equations~\eqref{eq:oddexample} and~\eqref{eq:binaryexample} realize every positive dimension in the table.

For dimension zero choose any $n$-dimensional $\F_p$-subspace $V\subset K$ with $n=3$ for odd $p$ and $n=4$ for $p=2$. Its monic root polynomial $P_V(X)=\prod_{v\in V}(X-v)$ is separable additive. Indeed $P_{\{0\}}=X$, and adjoining one independent vector $u$ replaces $P_V$ by $P_V^p-P_V(u)^{p-1}P_V$, by taking the product over cosets. Its splitting field is $K$, so~\eqref{eq:descent} gives zero defect. Finally a defect of dimension $d$ contains exactly $p^d-1$ nonzero classes.
\end{proof}

\subsection{What a ramified place can change}

The local condition in Theorem~\ref{thm:binary} and Corollary~\ref{cor:odd} can fail even for the same abstract action on the roots. Here is a modification over the original $K$.

\begin{proposition}\label{prop:contrast}
For each positive defect dimension in Theorem~\ref{thm:main}, there are two polynomials of the indicated degree over $K$ with isomorphic Galois groups and equivalent actions under this isomorphism. One has the prescribed defect dimension. The other has zero defect despite having a nonzero cyclic kernel.
\end{proposition}

\begin{proof}
Start with the corresponding example in this section. Keep $\alpha$ and replace $\beta$ by $\beta'$ satisfying
\[
                         (\beta')^p-\beta'=t^{-1}+t^{p+1}.
\]
At the chosen simple pole $v$ of $t$, every nonzero $\F_p$-linear combination of $t$ and $t^{-1}+t^{p+1}$ has pole order $1$ or $p+1$. Neither order is divisible by $p$. The independence argument of Lemma~\ref{lem:AS} now works over $K_v$ itself. Hence both the local and global groups are the entire translation plane.

Replace $\beta$ by $\beta'$ in the displayed basis of the original kernel, and take the monic root polynomial of the resulting space. The vectors remain independent. In odd characteristic, translation of $\beta'$ alone detects the coefficient of $\beta'-\alpha^2$. In characteristic two, translation of $\alpha$ alone detects both coefficients of the last two vectors, since $1,t$ are independent. The translation matrices are unchanged. The space is Galois stable, so its root polynomial is defined over $K$, and the action is faithful in each case. Indeed in odd characteristic a translation fixing $\alpha$ and $\beta'-\alpha^2$ fixes both generators, and in characteristic two faithfulness follows from~\eqref{eq:matrix}.

The cyclic kernel therefore has the original positive dimension. But now $D_v=G$, so the restriction at this single place kills the entire defect by~\eqref{eq:descent}.
\end{proof}

\subsection{The same splitting field and different defects}

For the three actions of Theorem~\ref{thm:binary}, knowing the orders $|D_v|$ suffices. In other actions the position of a subgroup inside the matrix group matters.

\begin{proposition}\label{prop:pair}
Over every global function field of characteristic two there are two separable additive polynomials of degree sixteen with the same splitting field and the same image in $\GL_4(\F_2)$ in suitable bases. Both have a one-dimensional space of classes soluble at almost all places. Their everywhere local defect dimensions are one and zero.
\end{proposition}

\begin{proof}
Take $\alpha,\beta$ from~\eqref{eq:AS} and adjoin $\gamma$ with $\gamma^2+\gamma=t^3$. Write $E'=K(\alpha,\beta,\gamma)$. A nonzero binary combination of $t,t^{-1},t^3$ has a pole of order one or three at the chosen simple zero or pole of $t$. The translation group is therefore $\F_2^3$.

Use the orderings $(a,b,c)=(\alpha,\beta,\gamma)$ and $(\alpha,\gamma,\beta)$. For each, put
\[
 M_{a,b,c}=\langle 1,t,a+tb,b+tc\rangle_{\F_2},\qquad
 P_{a,b,c}(X)=\prod_{m\in M_{a,b,c}}(X-m),\qquad x=a+tc .
\]
Translating $a$ and $c$ separately proves independence. A translation of $(a,b,c)$ by $(r,s,u)$ acts by a shear from the last two coordinates to the first two, with matrix
\[
                    Y=\mat{r&s\\s&u}.
\]
This gives a stable root space and a faithful action. Both polynomials are defined over $K$ and split over exactly $E'$. The two representations have the same image, but interchange the roles of the translations of $\beta$ and $\gamma$.

The cyclic kernel in~\eqref{eq:range} for the symmetric matrices is generated by the diagonal map $Y\mapsto(r,u)^{\mathsf t}$, a special case of~\cite[Theorem~3.1]{Pazzis}. Indeed for $z\in\ker Y$, the dot product of $z$ with the diagonal equals $z^{\mathsf t}Yz=0$, proving the image condition. Normalize any map by subtracting an evaluation to make it zero on the invertible matrix $E_{12}+E_{21}$. Its values on $E_{11},E_{22}$ are multiples of $e_1,e_2$, respectively. The all-ones matrix forces the two scalars to agree. The nonzero normalized map is realized by $gx-x=r+tu$, so $P_{a,b,c}(x)\in K$ represents its class.

At every zero of $t$ both the $\alpha$ and $\gamma$ equations split, and away from zeros and poles the extension is unramified. At a pole of $t$ the $\beta$ equation splits. At the chosen simple pole the whole plane fixing $\beta$ occurs as decomposition group, because every nonzero combination of $t,t^3$ has odd pole order there.

For the first ordering this plane is $s=0$. On it the diagonal map is evaluation at $(1,1)^{\mathsf t}$, so the class survives all local tests. For the second ordering the plane is $u=0$. On it any evaluating vector must be zero by the off-diagonal invertible matrix, which is incompatible with the value on $E_{11}$. The class fails at the chosen pole. Thus the decomposition group at that pole is the same subgroup of $\Gal(E'/K)$ in both cases, but its two matrix images differ.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Ordering & Blocks $Y$ at the simple pole & $\dim\cD_K^\omega$ & $\dim\cD_K$ \\
\midrule
$(\alpha,\beta,\gamma)$ & $s=0$ & $1$ & $1$\\
$(\alpha,\gamma,\beta)$ & $u=0$ & $1$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
In the second row the two blocks $Y$ with $s=1$ are invertible as maps from the quotient to the fixed plane. In the first row only one block is invertible. This also recovers both conclusions from Theorem~\ref{thm:places}.
\end{proof}

\Needspace{21\baselineskip}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}